\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=26mm,top=24mm,bottom=24mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath,inconsolata}
\usepackage{microtype,booktabs,tabularx,enumitem,fancyhdr,xcolor,titlesec,needspace}
\usepackage{hyperref}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
\fi
\definecolor{ink}{HTML}{182F41}
\definecolor{sea}{HTML}{006359}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdftitle={Five simple Dirichlet modes and joint prime laws for the Gaussian billiard},pdfsubject={Spectral theory and arithmetic statistics on hyperbolic three-space},pdfkeywords={hyperbolic billiards, Dirichlet spectrum, Gaussian integers, Hecke operators, joint Sato-Tate law, Lean},pdfauthor={Xan Morice-Atkinson}}
\setlist{leftmargin=1.8em,topsep=3pt,itemsep=3pt,parsep=2pt}
\newcommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{1pt}}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.6em}{}
\titlespacing{\section}{0pt}{13pt plus 3pt minus 2pt}{6pt}
\titlespacing{\subsection}{0pt}{9pt plus 2pt minus 1pt}{3pt}
\newtheoremstyle{result}{7pt}{7pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\renewenvironment{abstract}{\par\noindent\small\textbf{Abstract.}\enspace}{\par\medskip}
\newcommand*{\byline}{{\large Xan Morice-Atkinson\par}\vspace{3pt}
{\small\textbf{AI use.} GPT-6.3 Astra (OpenAI Codex) helped prepare and check this edition.\par}}
\newcommand{\paperhead}[1]{%
  \thispagestyle{firstpage}
  \begingroup\centering{\huge\bfseries\color{ink}#1\par}
  \ifx\byline\empty\else\vspace{7pt}{\large\byline\par}\fi
  \endgroup\medskip}

\numberwithin{equation}{section}

\begin{document}
\paperhead{Five simple Dirichlet modes and joint prime laws\\[2pt]for the Gaussian billiard}

\begin{abstract}
We determine the low Dirichlet spectrum of the three-dimensional Gaussian billiard and the distribution of the Fourier coefficients of each low mode over prime ideals. Exactly five eigenlines have frequency below \(25.7241\), and each is simple in the Dirichlet sector. Starting with a weak eigenvector, we construct a smooth field by signed radial averaging and recover two cuspidal Hecke eigenfields exchanged by reflection. The spectral count and construction of the pair use no global distribution theorem. Applying four automorphic results from the \(\mathrm{GL}_n\) solution of \texttt{constantterm/gln}, we prove that for a fixed mode the two normalized Hecke eigenvalues at a varying Gaussian prime ideal converge jointly in distribution to independent semicircular variables on \([-2,2]\). Both primes above each split rational prime enter the average. The scaled odd coefficient is the half-difference of the two eigenvalues. Its variance tends to \(1/2\) and its kurtosis to \(5/2\), with error \(O(X^{-1/2}\log^2 X)\) at norm cutoff \(X\). A density-one set of prime ideals supplies reference coefficients for reconstructing the pair up to exchange. The checked Lean export links the application to proofs of all four arithmetic inputs.
\end{abstract}
\noindent{\small\textbf{Keywords.} Gaussian integers, Dirichlet spectrum, Hecke operators, joint Sato--Tate law, Lean\par\noindent\textbf{MSC 2020.} 11F72, 11F30, 11F70, 58J50\par}

\section{The chamber and the two results}\label{result-and-scope}

Odd reflection extends a Dirichlet eigenfunction across each wall of the chamber. In the Gaussian billiard this symmetry hides the two Hecke eigenfields whose difference gives the physical wave. It also raises a statistical question. What distribution does the odd coefficient have when the wave is fixed and the prime varies?

The chamber arises in the Belinski--Khalatnikov--Lifshitz (BKL) description of four-dimensional Einstein--Maxwell--axion--dilaton gravity \cite[\S\S2--3]{DHY}. We take the idealized hyperbolic Dirichlet problem as our starting point. The approximation of the gravitational dynamics by this problem lies outside the theorem. The Eisenstein integer examples in the same reference concern a different billiard.

Write \(z=x+iv\) and let \(y>0\) be the height. We work on
\[
 D=\{(z,y):0<v<x<1/2,\quad y>0,\quad |z|^2+y^2>1\}.
\]
The positive Laplacian is \(\Delta^+=-y^2(\partial_x^2+\partial_v^2+\partial_y^2)+y\partial_y\).
Write \(dV=dx\,dv\,dy\) and \(d\mu=y^{-3}dV\). We close the form
\(\mathcal E(\psi,\psi)=\int_D y^{-1}|\nabla\psi|^2\,dV\) on \(C_c^\infty(D)\)
in the norm \((\mathcal E(\psi,\psi)+\|\psi\|_{L^2(d\mu)}^2)^{1/2}\).
Writing \(\psi=y^{3/2}u\) identifies the hyperbolic mass of \(\psi\) with the Lebesgue mass of \(u\). Set \(\lambda=1+\varepsilon^2\) with \(\varepsilon\ge0\).

\begin{theorem}[Spectrum]\label{thm:count}
Exactly five complex eigenlines have \(\varepsilon<25.7241\). All are simple in this Dirichlet sector. With eigenvalues ordered from zero and repeated according to multiplicity, the enclosures in Table~\ref{tab:bands} hold. In particular,
\[
 650\le\lambda_4<3313601/5000=662.7202,\qquad \lambda_5\ge664 .
\]
Each line admits a real representative with a global signed weak extension.
\end{theorem}

\begin{table}[!ht]
\centering\small
\caption{The numerical frequencies in the second column are from Then \cite[Table~1, class G]{Then}. The last two columns are certified bounds on \(\lambda_j\). A dash indicates that no value is needed.}\label{tab:bands}
\smallskip
\begin{tabular}{@{}crrr@{}}
\toprule
\(j\)&Numerical \(\varepsilon_j\)& Lower bound (inclusive)&Upper bound (strict)\\
\midrule
0 & 17.45131992 & 300 & 306\\
1 & 20.70798880 & 420 & 430\\
2 & 22.96230105 & 520 & 529\\
3 & 23.88978413 & 560 & 572\\
4 & 25.72392169 & 650 & 662.7202\\
5 & --- & 664 & ---\\
\bottomrule
\end{tabular}
\end{table}

For example, Then's fifth numerical frequency gives \(\lambda\simeq662.7201471\). Theorem~\ref{thm:count} identifies this line by order and interval. It makes no claim about the accuracy of the printed digits. The symmetry pairing due to Steil, discussed in \cite[pp.~21--25]{Then}, allows an even partner at the same eigenvalue.

\Needspace{17\baselineskip}
Let \(K=\mathbb Q(i)\). We count all nonzero prime ideals \(\mathfrak p\) of \(\mathbb Z[i]\) with \(N\mathfrak p\le X\) at integer cutoffs \(X\), retaining both primes over every split rational prime. Write \(\pi_K(X)\) for the count and \(E_X\) for the uniform average over this set when it is nonempty. For fixed \(j\), let \(B_n\) denote the Fourier coefficients of the signed wave in the convention of Section~\ref{the-coefficients-and-the-physical-normalization}. Unit invariance allows ideal labels.

\begin{theorem}[Joint law for a fixed mode]\label{thm:law}
For each of the five lines there is a pair of distinct full-level cuspidal Hecke eigenfields exchanged by reflection. Normalize the first coefficient of each to one. Denote their Hecke systems by \(a_n\) and \(a_{\bar n}\). For some real \(s\ne0\),
\[
 x_{\mathfrak p}=a_{\mathfrak p},\qquad z_{\mathfrak p}=a_{\bar{\mathfrak p}},\qquad
 b^-_{\mathfrak p}:=sB_{\mathfrak p}=(x_{\mathfrak p}-z_{\mathfrak p})/2 .
\]
For every continuous \(f:\mathbb R^2\to\mathbb R\),
\[
 E_X f(x_{\mathfrak p},z_{\mathfrak p})
 \longrightarrow \int_{[-2,2]^2} f(t,w)\rho(t)\rho(w)\,dt\,dw,
 \qquad \rho(t)=\pi^{-1}\sqrt{1-t^2/4}.
\]
For each fixed polynomial the error is \(O_{j,f}(X^{-1/2}\log^2 X)\). All odd moments of \(b^-\) vanish at every whole cutoff. Its second moment, fourth moment and kurtosis converge to \(1/2\), \(5/8\) and \(5/2\), respectively, with the same order of error. The prime ideals with \(B_{\mathfrak p}\ne0\) have density one. Each such prime can serve as a reference for recovering the pair from the odd series, up to exchange.
\end{theorem}

Thus the limiting odd law is that of \((U-V)/2\) for independent semicircular \(U,V\). The independence concerns conjugate labels for one fixed wave. It makes no assertion about dependence across the five eigenlines. Every conjugation-fixed prime, including the prime over \(2\) and the inert primes, contributes zero to the odd series. Selecting just one prime above each split rational prime can destroy the cancellation. We form the kurtosis only when the empirical variance is positive.

\paragraph{Arithmetic inputs to Theorem~\ref{thm:law}.}
The count, the construction of the two parents and the reconstruction identity precede the global distribution argument. For the joint law, its rate and the density conclusion we apply four results from \code{constantterm/gln} at revision \code{2e2c0bfdd88e} \cite{GLn,MIT}. In the \code{Results} namespace these are
\begin{quote}\small\ttfamily\raggedright
words,\quad ramanujan\_selberg,\\
cusp\_forms\_equiv\_irreducible\_representations,\\
riemann\_hypothesis\_automorphic\_and\_sato\_tate.
\end{quote} The local application takes their statements as hypotheses. The combined export supplies all four proofs, giving a closed theorem. Section~\ref{verification} describes the verification and the remaining question for mathematical review, namely the correspondence between the formal definitions and the interpretation here.

\paragraph{Proof strategy.}
The count below uses the Dirichlet form. Section~\ref{from-the-scalar-quotient-to-the-weak-eigenline} identifies a smooth odd field on the weak line and diagonalizes the Hecke action. Section~\ref{the-coefficients-and-the-physical-normalization} fixes the scale and proves reconstruction. Sections~\ref{attaching-the-two-automorphic-representations}--\ref{the-scalar-quotient-and-the-verified-adelic-construction} verify the arithmetic hypotheses and derive the law.

\Needspace{7\baselineskip}
\subsection{Counting the lines with multiplicities}
The energy identity forces every eigenvalue to be real. To check discreteness, extend a compactly supported test $\psi$ by zero on each triangular slice. The first transverse Dirichlet value is $20\pi^2$, so the mass above $Y$ is at most the energy divided by $20\pi^2 Y^2$. Local Rellich compactness and this uniform tail bound give compact embedding by completion. Vertically, integrating $(|\psi|^2/y^2)'$ and using Cauchy--Schwarz bounds the mass by the vertical energy. Since $y^2>1/2$, the quotient is at least $1+10\pi^2$. For the lift the weaker bound \(\lambda\ge2\) proved in \code{lower\_mode} in \code{gaussian/Spectrum.lean} suffices.

Write \(Q\) for energy and \(M\) for mass. We describe the two sides of the min--max argument in \code{exact/Windows.lean}. Indexing begins at zero, with multiplicities. The intervals are disjoint and \(662.7202<1+25.7241^2=662.72932081<664\). They imply simplicity and a gap strictly greater than \(6399/5000\) above the fifth line.

\textbf{Upper bounds.} Five trial polynomials and their derivatives give the energy matrix $Q$ and the mass matrix $M$. The proof restores the wall factors and evaluates the triangular moments using integer products in base $2^{768}$. It bounds the contributions from adjacent digits before extracting an integer. All 25 entries of each matrix are checked at the original scale. At the upper thresholds the corresponding leading blocks of $Q-rM$ are negative definite. The five sign tests are recorded in \texttt{kernel/Upper.lean}. Hence a negative block of size \(j+1\) gives \(\lambda_j<r\).

\paragraph{Reduction to one-dimensional energies.}
Set \(s=\log(\sqrt{2}\,y)\) and \(W=\psi/y=\sqrt y\,u\). Extend \(W\) by zero to the cylinder over \(0<v<x<1/2\), \(s>0\). For a real compactly supported test, the vertical part of the energy contains \((W_s+W)^2\). The cross term integrates to zero. Thus at threshold \(R\),
\[
 Q-RM=\int\!\left(|W_s|^2+\tfrac12 e^{2s}|\nabla_{x,v} W|^2-(R-1)|W|^2\right)\,dx\,dv\,ds.
\]
Antisymmetrizing products of sines on the square gives triangular Dirichlet modes of eigenvalue \(4\pi^2\mu\), \(\mu=m^2+n^2\), \(m>n\ge1\). Retain the 140 modes with \(\mu\le400\). Each coefficient has potential \(2\pi^2\mu e^{2s}-(R-1)\). For the orthogonal remainder the transverse inequality gives potential at least \(2\pi^2\cdot401-663>7250\). The proof in \code{energy/Transverse.lean} obtains this inequality by approximation and Green's identity.

For each retained coefficient, take \(1440\) cells of length \(\Delta=173/180000\), with the first value zero and the last free. The energy farther up is nonnegative. For a certified lower potential \(V\ge-663\) on one cell with endpoint values \(A,B\), \code{count/Slab.lean} bounds its energy below by
\[
 \frac{(A-B)^2}{\Delta}
 +\frac{\Delta V}{1+\Delta^2V/4}\,\frac{A^2+AB+B^2}{3}.
\]
Summing gives a tridiagonal quadratic form in the nodal values \(X_i\), with zero coupling between successive modes.

\paragraph{How the curved wall enters.}
At nodes \(10,20,\ldots,350\) the extended wave vanishes on the excluded part of the slice. A test supported there therefore pairs with the residual by the negative of its pairing with the retained modes. We use a \(k\)-parameter family of such tests, with parameter \(\eta\in\mathbb R^k\). Around each node use an interval of width \(w=10\Delta\). Their interiors are disjoint. Projecting the residual onto a normalized test direction and rescaling the interval to \([0,1]\) gives a scalar function \(f\). For any real \(\xi\),
\[
 \int_0^1\left(7250w f^2+\frac{(f')^2}{w}\right)dt
 \ \ge\ 2\xi f(1/2)-\frac{\xi^2}{65}.
\]
Indeed, on each half let \(a\) be its outer endpoint. Completing squares against \(\xi\) and \(w\xi(t-a)\) leaves the derivative of \(2\xi(t-a)f(t)\) and a penalty. The halves together cost
\[
 \xi^2\left(\frac1{7250w}+\frac{w}{12}\right)
 =\xi^2\frac{16419941}{1083672000}\le\frac{\xi^2}{65}.
\]
This is \code{trace\_midpoint} in \code{count/Trace.lean}. Choosing the signed test amplitudes \(\xi_l(\eta)\) converts the midpoint terms into \(2\sum_i c_i(\eta)X_i\) by the wall identity. The Gram matrix \(G\) represents \(\sum_l \xi_l(\eta)^2/65\).

\paragraph{Elimination and the dimension bound.}
Write \(a_i,b_i\) for the diagonal and the coupling to the preceding node. Starting with \(p_0=a_0,\ z_0=c_0\), form
\[
 p_i=a_i-b_i^2/p_{i-1},\qquad z_i=c_i-(b_i/p_{i-1})z_{i-1}.
\]
Completing the squares in order gives
\[
 Q-RM\ \ge\ \sum_i p_i\left(X_i+\frac{b_{i+1}X_{i+1}+z_i(\eta)}{p_i}\right)^2
 -\eta^\mathsf{T}D\eta,\qquad D=G+\sum_i z_i^\mathsf{T}z_i/p_i ,
\]
where the last coupling is zero. Integer matrix products carry the recurrence between the wall nodes. Enclosures of the trigonometric projections control the sources \(c_i\). With the penalty denominator cleared, \code{channel\_sum} in \code{kernel/Reassemble.lean} identifies the sum of the 140 contributions with \(65D\) entry by entry. The endpoint tests in \code{kernel/Lower.lean} give diagonal entries of \(D\) at most \(-10^{-5}\) and off-diagonal magnitudes at most \(10^{-6}\). Since \(k\le10\), we have \(D\le-10^{-6}I\).

For \(j=0,\ldots,5\) in Table~\ref{tab:bands}, the respective auxiliary dimensions are \(k=2,3,5,5,8,7\). The pivot signs leave at most \(j+k\) negative squares, with every pivot nonzero. Setting their linear coordinates to zero makes \(Q-RM-10^{-6}\|\eta\|^2\) nonnegative on the kernel of a map to \(\mathbb R^{j+k}\). If \(\lambda_j<R\), the first \(j+1\) eigenvectors span a strictly negative space for \(Q-RM\). Approximation in form norm preserves strict negativity on this finite-dimensional space. Adjoining the \(k\) auxiliary directions gives \(j+1+k\) negative directions, so the kernel contains a nonzero negative vector. This contradiction proves \(\lambda_j\ge R\). At \(R=664\) the dimensions are \(13\) and \(12\). See \code{Channels.kernel}, \code{count/Sixth.lean} and \code{exact/Windows.lean}.

This proves Theorem~\ref{thm:count}. The count concerns all nonzero weak complex eigenstates with real part of the eigenvalue below 664. Each such state lies on the complexification of one of the five real lines. The remainder of the argument starts with an individual real representative.

\section{From the scalar quotient to the weak eigenline}\label{from-the-scalar-quotient-to-the-weak-eigenline}

The quotient for the parents is the projective image of \(\mathrm{GL}_2(\mathbb Z[i])\) on hyperbolic three-space. Including the quarter-turn is important. The scalar quotient has the two chamber sheets related by \(R(z,y)=(\bar z,y)\). \code{Double.\allowbreak{}globalRestriction} identifies the global odd weak solution space at fixed \(r\) with the chamber Dirichlet solution space at the same \(r\) by restriction and signed extension. Its inverse has opposite values on the two sheets. The proof below reaches the classical scalar theory directly from the weak problem and returns to the original line with its mass normalization intact.

\subsection{The classical data}\label{the-classical-data}

A \code{Principal} is a real smooth scalar eigenfield \(F\) at \(\lambda>1\), invariant under inversion and Gaussian units, decaying uniformly at the cusp. It has an actual summable expansion with \(A_0=0\), \[
 F(z,y)=\sum_{n\in\mathbb Z[i]} A_n\,y\,K_{i\sqrt{\lambda-1}}(2\pi|n|y)
               e^{2\pi i\,\mathrm{Re}(nz)} .
\] The zero term is conventionally zero. The kernel at positive argument is defined by the integral \(\int_0^\infty \exp(-2\pi t\cosh s)\cos(\sqrt{\lambda-1}s)\,ds\) in \code{Bessel.\allowbreak{}lean}. Integrability for \(t>0\) is proved. For the classical identification see \cite[Eq.~10.32.9]{DLMF}. In Liu and Qi~\cite[\S\S2.1.3--4]{LQ}, take \(2t_F=\varepsilon\), and write the inverse-different label as \(m=n/2\) up to a unit. This gives \(4\pi|m|y=2\pi|n|y\) and \(\mathrm{Tr}(mz)=\mathrm{Re}(nz)\).

The desired parents are simultaneous eigenfunctions of the geometric operators \[
 H_p F=\frac{F(pz,|p|y)+\sum_{d\bmod p}F((z+d)/p,y/|p|)}{|p|}
\] for Gaussian primes \(p\). The two mass restrictions \(F/y^{3/2}\) and \((F\circ R)/y^{3/2}\) on \(D\), extended by zero, belong to \(L^2\). The prime eigenvalues will be derived.

\subsection{The lift of a simple weak line}\label{the-lift-of-a-simple-weak-line}

Write \(J\) for the mass map from the graph domain. \code{LiftAt\ r\ u} asks for a finite-dimensional real inner-product space \(V\), a scalar space \code{Block\ V\ r} and \(v\in V\) with the pair of sheet restrictions \((Ju,-Ju)\). Here is what \code{Block} supplies.

\begin{itemize}
\tightlist
\item
  A real-linear assignment \(v\mapsto F_v\) of real, smooth, translation-periodic, inversion- and unit-invariant fields solving \(\Delta^+ F_v=rF_v\) and tending to zero uniformly high in the cusp. The displayed summable expansion holds with zero constant term. Translation periodicity follows from the series.
\item
  An injective real-linear map to the two \(L^2\) mass coordinates, agreeing almost everywhere with these restrictions.
\item
  Symmetric endomorphisms on \(V\) acting by the displayed geometric sums for every prime. No commutation, eigensystem, parent coefficients or prime statistics appear as hypotheses.
\end{itemize}

For each simple weak line \code{Smoothing.lift\_line} proves \code{LiftAt} directly. Its proof uses the normalized simplicity equation \(w=\langle u,w\rangle_H u\) for every weak eigenvector \(w\) at the same eigenvalue. We apply it to the five lines counted above.

To see the mechanism, the Fourier coefficient arrays determine elements of \(V\) by separation. The operators induce the coefficient recurrences below. On unit-invariant arrays they agree at associates and commute at relatively prime labels. Thus \code{Block.\allowbreak{}commute} holds. The finite-dimensional simultaneous eigenspace theorem for commuting symmetric endomorphisms gives \code{Block.\allowbreak{}diagonalize}. In particular the vector \((Ju,-Ju)\) lies in the span of two-sheet restrictions of principal Hecke eigenfields. The functional \((a,d)\mapsto\langle Ju,a-d\rangle\) takes the value \(2\|Ju\|^2\) there, hence detects some eigenfield. This is \code{LiftAt.\allowbreak{}detect}.

\subsection{Producing a nonzero smooth field from the weak mass}\label{producing-a-nonzero-smooth-field-from-the-weak-mass}

Let \(u\) be a weak eigenvector at \(r\), with \(Ju\ne0\). Write \(dV=dx\,dv\,dy\) and \(d\mu=y^{-3}dV\). Define \[
 L_u(g)=\int_D (Ju)(w)\frac{g(w)}{y_w^{3/2}}\,dV(w).
\] The density \(f=\mathbf{1}_D(Ju)y^{-3/2}\) is integrable by Cauchy--Schwarz and \(\mu(D)<\infty\). For a smooth field \(g\) odd under the wall generators, with \(g\) and \(\Delta^+g\) zero above some height in \(D\), \code{Smoothing.\allowbreak{}transpose} proves \[
 L_u(\Delta^+g)=rL_u(g).
\] The boundary is significant here. The restriction of \(g\) can meet a mirror. Extend \(g/y^{3/2}\) smoothly below the chamber by a height cutoff and use the compact interior truncations described at the end of this section. Put \(k=\mathbf{1}_D(\Delta^+g)y^{-3/2}\). For \(n\ge m\) the truncations satisfy \(\mathcal E(v_n-v_m,v_n-v_m)\le\langle k,J(v_n-v_m)\rangle\). The right side tends to zero by mass convergence. The limit is in the graph space, and integration by parts first on the core and then by density gives the energy pairing with \(k\). Testing the weak equation proves the assertion. See \code{link/\allowbreak{}Source.\allowbreak{}lean} and \code{link/\allowbreak{}Transpose.\allowbreak{}lean}.

Use the matrix group \(\widetilde\Gamma=\mathrm{GL}_2(\mathbb Z[i])\) with its scalar kernel of size \(m=|\mathbb Z[i]^\times|\). For \(x=(z,t),w=(\zeta,s)\) and a smooth real profile \(h\) vanishing above 1 put \[
 q(x,w)=\frac{|z-\zeta|^2+(t-s)^2}{ts},\quad
 K_h(x,w)=\sum_{g\in\widetilde\Gamma}h(q(gx,w)),\quad
 P_h(x,w)=K_h(x,w)-K_h(x,Rw).
\] This uses a classical point-pair invariant, equal to \(2(\cosh d(x,w)-1)\). Compare Laaksonen~\cite[pp.~76, 79]{Laaksonen}. The invariant and the required properties of the sum are proved directly here. Symmetry follows by reindexing with \(g^{-1}\). Conjugating matrix entries shows that \(P_h\) is odd under \(R\) in each variable. It is invariant under \(\widetilde\Gamma\) in each variable, so it has all the required wall signs.

For \(x\) in a bounded box separated from height zero and \(w\in\overline D\cup R\overline D\), only finitely many matrices are needed, uniformly on that box. Indeed \(q(gx,w)\le1\) bounds the height ratio in both directions by 3 and the horizontal displacement by twice the height of \(gx\). A nonzero lower left entry forces \(y_{gx}\le1/t\) and a zero one gives \(y_{gx}=t\). Thus \(w\) has bounded height and \(gx\) stays in a bounded region away from height zero. In the matrix formula for \(gx\) the lower row norm of \(g\left(\begin{smallmatrix}t&z\\0&1\end{smallmatrix}\right)\) is determined by the height and the upper row norm by the height and horizontal coordinate. This bounds all four Gaussian entries. The proofs in \code{link/\allowbreak{}Boxes.\allowbreak{}lean} and \code{link/\allowbreak{}LocallyFinite.\allowbreak{}lean} also apply to the derived profiles.

The invariant gives the radial identity in either variable \[
 \Delta^+ h(q)=(\mathcal D h)(q),\qquad
 \mathcal D h(q)=-(q^2+4q)h''(q)-3(q+2)h'(q).
\] Consequently \(F_h(x)=L_u(P_h(x,\cdot))\) is smooth and \(\Delta^+ F_h=rF_h\). Locally, all integrals can be taken over a fixed compact truncation with a fixed finite sum. The parameter derivatives of every order are bounded there times the integrable density. Thus the Laplacian can be moved under the integral, transferred to the second variable and evaluated by transposition. This is \code{Smoothing.\allowbreak{}mollify\_\allowbreak{}solves}. No pointwise regularity of \(Ju\) is used.

\subsection{Controlling the cusp and proving detection}\label{controlling-the-cusp-and-proving-detection}

Choose \(h=1\) for negative arguments as well, so \(\|h''\|_\infty=C<\infty\). For \(x,w\in D\), \(t\ge7\), a contributing matrix must be upper triangular, with \(y_{gx}=t\le3s\), \(|z_{gx}|\le3t\) and upper right entry of modulus at most \(4t\). The common list of candidate matrices has at most \(250000t^2\) entries. The direct absolute bound on the separate sums would grow with height.

Let \(T(\zeta,s)=(-\zeta,s)\). Since \(T\) is in the group action, twice \(P_h\) is the sum over this list of \[
 h(q(gx,w))-h(q(gx,Rw))+h(q(gx,Tw))-h(q(gx,TRw)).
\] The two increments in this second difference are \(4\mathrm{Im}(z_{gx})\mathrm{Im}(\zeta)/(ts)\) and \(4\mathrm{Re}(z_{gx})\mathrm{Re}(\zeta)/(ts)\). Each increment has modulus at most \(36/t\). Each summand is therefore bounded by \(C(36/t)^2\), canceling the growth of the list. If \(t>3s\) every term vanishes. This proves the required uniform bound in \code{Smoothing.\allowbreak{}kernel\_\allowbreak{}bound}. Integrability of \(f\), compactness at low height and chamber reduction yield \code{Smoothing.\allowbreak{}mollify\_\allowbreak{}bound}.

For nonvanishing, take a Lebesgue point \(x\in D\) of \(f\) with \(f(x)\ne0\). In the coordinate maximum norm choose a closed ball \(B_\rho(x)\subset D\) with \(2\rho\le t\) and \[
 \int_{B_\rho(x)}|f(w)-f(x)|\,dV(w)<|f(x)|\,\mathrm{vol}(B_{\rho/8}(x)).
\] With \(\beta=(\rho/(2t))^2\), take \(h(q)=\eta(2-2q/\beta)\) for the transition \(\eta\) below. The bump \(h(q(x,\cdot))\) is one on the smaller ball, zero outside the larger one and takes values in \([0,1]\). By interior uniqueness on \(D\cup RD\), only scalar matrices contribute and the reflected summands vanish. Hence \(F_h(x)=m\int_{B_\rho(x)} f(w)h(q(x,w))\,dV(w)\). The inequality makes this nonzero. The bump can depend on the given line. See \code{Smoothing.\allowbreak{}find\_\allowbreak{}ball}, \code{Scale.\allowbreak{}localized} and \code{Smoothing.\allowbreak{}detects}.

\subsection{The Hecke module and its inner product}\label{the-hecke-module-and-its-inner-product}

Take the space of all bounded smooth real invariant fields at \(r\). Equip it with the two-sheet inner product, which is positive definite by continuity, reduction to the closed sheets and density of their interiors. The operators \(H_p\) preserve this space. The branches preserve the equation by the dilation and rotation identities. Translation, unit rotation and inversion permute the branches modulo the integral action. The matrix \(\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\) swaps zero and infinity and sends other labels to their negative reciprocals. The two-sheet restriction is linear and injective. See \code{Surface.\allowbreak{}ambient}, \code{Surface.\allowbreak{}Good.\allowbreak{}stable} and \code{Surface.\allowbreak{}faithful}.

Here is the integration argument for symmetry. The measure \(\mu\) is invariant under the complex general linear group by the Jacobian formulas for affine maps and spherical inversion and a Bruhat decomposition. Put \(Q=D\cup RD\). The height reduction and strict interior inequalities in Section~\ref{the-scalar-quotient-and-the-verified-adelic-construction} prove that every point has a translate in \(\overline Q\) and that two representatives in \(Q\) differ only by a scalar unit. Discarding all translates of the null boundary gives \(\sum_{g\in\widetilde\Gamma}\mathbf{1}_Q(gx)=m\) almost everywhere. This is \code{Cover.\allowbreak{}multiplicity}.

For a Gaussian prime \(p\) put \(B_\infty=\mathrm{diag}(p,1)\) and \(B_d=\left(\begin{smallmatrix}1&d\\0&p\end{smallmatrix}\right)\) for \(d\bmod p\). Each integral matrix \(A\) with determinant associated to \(p\) is uniquely \(g B_j\) for \(g\in\widetilde\Gamma\). The index \(j\) is found from the columns modulo \(p\). For a nonnegative measurable observable \(b\) invariant in each argument it follows by summing the multiplicity identity that \[
 m\sum_j\int_Q b(x,B_jx)\,d\mu(x)=
 \sum_A\int \mathbf{1}_Q(x)\mathbf{1}_Q(Ax)b(x,Ax)\,d\mu(x).
\] The involution \(A\mapsto\operatorname{adj} A\) acts projectively by inversion. Changing variables \(x\mapsto Ax\) on the right interchanges the arguments of \(b\). The degree cancels. Apply the identity to positive and negative parts of \(G(x)F(w)\), using boundedness and finite covolume, and divide by \(|p|\). This proves \(\langle H_p F,G\rangle=\langle F,H_p G\rangle\) in \code{Cover.\allowbreak{}reciprocity}, via \code{Cover.\allowbreak{}exchange}. It includes the ramified prime.

The Fourier analysis below supplies cusp decay and finite dimensionality for this whole space at \(r>1\), which follows here from the coercive estimate \(r\ge2\). Apply the form-domain argument below to \(F_h\) itself. Its mass is \(Jv\) for a weak vector \(v\) at the same eigenvalue, with \(Jv\ne0\) by continuity and detection. Its two restrictions are \((Jv,-Jv)\). Simplicity gives \(v=\alpha u\), \(\alpha\ne0\). Scaling the vector in the module by \(\alpha^{-1}\) gives exactly \((Ju,-Ju)\). This proves \code{Smoothing.\allowbreak{}lift\_\allowbreak{}line} and hence \code{Smoothing.\allowbreak{}physical\_\allowbreak{}parents} after diagonalization.

\subsection{Fourier expansion and finite dimensionality}\label{fourier-expansion-and-finite-dimensionality}

A real periodic bounded eigenfield gives a bounded continuous function on the two-torus at each height. For \(n=a+ib\) the frequency is \((a,-b)\). Translation invariance of torus Haar measure gives the phase law under an arbitrary horizontal shift. Differentiating twice recovers the horizontal multiplier \(-(2\pi|n|)^2\). Differentiation under the integral uses compact height bands, including a uniform bound on each differentiated integrand. Evenness under \(z\mapsto-z\) makes each coefficient \(f_n\) real. The projected equation is \[
f_n''=f_n'/y+\big((2\pi|n|y)^2-r\big)f_n/y^2.
\] For \(n=0\), the quantity \(((yf_0'-f_0)^2+(r-1)f_0^2)/y^2\) is constant. Boundedness and the mean value theorem on \([a,2a]\) force it to be zero as \(a\) grows, so \(f_0=0\) for \(r>1\).

For \(c=2\pi |n|>0\), put \(\nu=\sqrt{r-1}\). The integral for \(K_{i\nu}\) satisfies the modified Bessel equation by differentiation and integration by parts. At argument \(x=cy=2\pi t\), \(t=|n|y\), it is positive for \(x>\nu^2\), as proved in \code{Harmonic.\allowbreak{}K\_\allowbreak{}positive}. The wave \(yK_{i\nu}(cy)\) is a bounded solution, nonzero at a sufficiently large \(y\). To see uniqueness, subtract a multiple matching the other solution there. Where the potential is nonnegative, \((f f'/y)'=(f'^2+((cy)^2-r)f^2/y^2)/y\ge0\). Strictly positive flux would force unbounded growth. Starting from a zero, the difference thus vanishes on the tail and, by a backward energy estimate, throughout \(y>0\). The proof uses neither an asymptotic expansion of \(K\) nor a sign assumption near zero.

The Bessel integral gives \(t|K_{i\nu}(2\pi t)|\le (2/\pi)e^{-\pi t}\). Evaluate each nonzero coefficient at height \(s/|n|\) with \(K_{i\nu}(2\pi s)\ne0\). If \(\|F\|_\infty\le C\), its amplitude at height \(y\) is bounded by \[
C\frac{2}{\pi s |K_{i\nu}(2\pi s)|}\,e^{-\pi y|n|}.
\] The lattice sum is finite at each positive height. Torus Fourier inversion yields the expansion and dominated convergence gives uniform decay. This is \code{Harmonic.\allowbreak{}expansion}.

For \(y\ge1/2\) choose a finite set of frequencies closed under conjugation so that the omitted majorant is less than \(C/4\), independently of the field. If the retained coefficients vanish, both the field and its mirror are bounded by \(C/4\) in this region. Wall reduction preserves the sum of their absolute values and brings every point to height at least \(1/2\). Taking \(C\) to be the supremum gives \(C\le C/2\). Thus finitely many real coefficients separate the entire space. Uniqueness of coefficients makes this map linear. \code{Harmonic.\allowbreak{}finite\_\allowbreak{}space} proves finite dimensionality without assuming spectral discreteness or a Hecke basis.

\subsection{The form-domain argument}\label{the-form-domain-argument}

Put \(g=F-F\circ R\) and \(u_g=g/y^{3/2}\). For the odd smoothed field \(F_h\) this gives \(2F_h\), with the factor absorbed into the normalization. The four wall symmetries follow from the periodic expansion, unit rotation and inversion. Reflection commutes with \(\Delta^+\), so \(\Delta^+g=\lambda g\). The walls give zero boundary values. Uniform cusp decay and compactness of a truncated closed chamber imply that each fixed nonzero superlevel of \(|g|\) is relatively compact in \(D\). The mass function can be smoothly extended away from the chamber, since the chamber closure has height bounded away from zero.

For a smooth nondecreasing transition \(\eta\) equal to zero below 0 and one above 1 put \[
 C_n(s)=\int_0^s\eta((n+1)t^2-1)\,dt,\qquad v_n=\mathbf{1}_D C_n(g)y^{-3/2}.
\] These are smooth compactly supported interior functions. They converge in mass by domination. For direction \(e\) the graph derivative is \(L_e u=y\partial_e u+\tfrac32(\partial_e y)u\). On \(D\), \(L_e v_n=C_n'(g)L_e u_g\). For \(n\ge m\) the slope difference lies in \([0,1]\). Squaring it decreases it. Integrating and using the classical equation against \(v_n-v_m\) gives \[
 \mathcal E(v_n-v_m,v_n-v_m)
 \le \lambda\langle \mathbf{1}_D u_g,v_n-v_m\rangle_{L^2}.
\] Here \(\mathcal E\) sums the three flux pairings. The right side tends to zero. Completeness gives a weak graph limit \(w\) with mass equal to the sheet difference. Green's identity on the compact core extends by continuity. This proves \code{Clip.\allowbreak{}dirichlet} and \code{Scalar.\allowbreak{}dirichlet} without assuming finite energy or a boundary trace theorem for the chosen field.

\paragraph{Selection.} The eigenfield detected in Section~\ref{the-lift-of-a-simple-weak-line} has a jump \(w\) with nonzero mass pairing with \(u\). Testing the two weak equations against one another forces equality of eigenvalues. Simplicity gives \(w=c u\) with \(c\ne0\). The mass restriction identifies the physical representative almost everywhere on \(D\) and the continuous reflected wave is determined everywhere on the upper space. See \code{LiftAt.\allowbreak{}detect}, \code{choose\_\allowbreak{}one} and \code{Smoothing.\allowbreak{}named\_\allowbreak{}parents}.

\section{The coefficients and the physical normalization}\label{the-coefficients-and-the-physical-normalization}

The Fourier index is a Gaussian integer before passage to ideals. At every height the sum permits character orthogonality. A nonzero field makes the common kernel nonzero somewhere, so equality of fields at all heights recovers all nonzero labels. Unit rotation forces invariance under associates. The two kinds of terms of \(H_p\), including the complete additive sum modulo \(p\), give \[
 T_p A(n)=A(pn)+\mathbf{1}_{p\mid n} A(n/p)=\lambda_p A(n).
\] If \(A_1=0\), induction by proper divisibility gives zero at every label, contradicting the detected jump. Hence \(\lambda_p=A_p/A_1\). This yields the normalized multiplicative system and prime-power recurrence. Conjugating \(z\) reindexes the series by \(n\mapsto\bar n\) and also conjugates the Hecke index. The two parent systems are therefore \[
 a_n=A_n/A_1,\qquad d_n=a_{\bar n}.
\] Write \(B_n\) for the coefficients of the actual physical representative \(\psi\). Then \[
 B_n=\frac{A_n-A_{\bar n}}{c},\qquad s=\frac{c}{2A_1}\ne0,
 \qquad s B_n=\frac{a_n-d_n}{2}.
\] The scaling \(s\) is essential. Graph normalization of the physical eigenvector need not give \(s=1\). The reported variance and fourth moment belong to \(sB\).

These conclusions use \code{Form.\allowbreak{}first}, \code{Entry.\allowbreak{}parents} and \code{Chosen.\allowbreak{}unique}. The last theorem combines continuity, the four reflections, reduction to the chamber and Fourier uniqueness. Among expansions of the same wave in this convention, the coefficients are unique and the pair is unique up to simultaneous exchange of the parents and negation of \(s\). A nonzero odd wave forces a split prime distinguishing the two eigenvalue systems by multiplicativity and the prime-power recurrence.

At \textbf{any} prime \(p\) with \(B_p\ne0\) one obtains the even part and the scale from the odd series alone. Put \[
 E_p(n)=\frac{T_p B(n)-[B_{p^2}/(2B_p)] B_n}{B_p}.
\] The two Hecke equations give \(B_{p^2}/(2B_p)=(a_p+d_p)/2\) and \(E_p(n)=(a_n+d_n)/2\). Consequently \[
 s^2=\frac{E_p(p^2)+1-E_p(p)^2}{B_p^2},\qquad a_n,d_n=E_p(n)\pm sB_n.
\] Here one chooses the prime for the reconstruction and uses the indicated coefficients of the series. A lone number \(B_p\) does not determine the entire wave. The proof \code{Chosen.\allowbreak{}recover} also shows that every admissible \(p\) is split.

De Clerck, Hartnoll and Yang~\cite[Eqs.~(87)--(88) and Appendix~C]{DHY} give the projection and its inversion. The quarter-turn changes the Fourier convention only by a unit. Figure~4 and Eq.~(113) of \cite{DHY} compare 650 Gaussian Hecke values at \(\varepsilon\simeq25.7239\) with the semicircle of radius 2 and peak \(1/\pi\). The caption of Figure~5 of \cite{DHY} gives 1300 odd coefficients. The word ``convolution'' there requires a change of scale. Equation (88) gives the half-difference with density \(2(\rho*\rho)(2t)\), support \([-2,2]\) and central height \(2\int \rho^2=16/(3\pi^2)\simeq0.54038\). This agrees with the scale of Figure 5. Omitting the half doubles the support radius and halves the peak. Both choices have the same kurtosis. The figures are numerical evidence. A sample size alone does not determine the treatment of conjugate labels. The fixed-prime eigenstate average in \cite[\S5.5]{DHY} is a separate problem.

\section{Attaching the two automorphic representations}\label{attaching-the-two-automorphic-representations}

Three lemmas supply the geometric inputs, namely \code{gaussianAtlas}, \code{gaussian\_\allowbreak{}geometry} and \code{gaussian\_\allowbreak{}radial}. The model \code{fieldModel} is a subfield of the specified algebraic closure, isomorphic via \code{modelEquiv} to the fraction field of \(\mathbb Z[i]\). The complex place extends the chosen embedding of its Gaussian integers. Section~\ref{the-scalar-quotient-and-the-verified-adelic-construction} describes the constructions.

\begin{itemize}
\tightlist
\item
  \code{Chart} supplies a point of upper space for every adelic matrix, surjectivity modulo the Bianchi generators, invariance modulo those generators under rational left multiplication, the center and each finite integral group, and a bijection between the classes in \(K_v\operatorname{diag}(\pi,1)K_v/K_v\) and the classical neighbours.
\item
  \code{Sections} gives continuous local representatives and a measurable horizontal coordinate on each unipotent orbit at fixed positive height, with periodicity modulo the Gaussian lattice and every complex translation realized. The constructed coordinate is continuous.
\item
  \code{Arch} expresses the action of archimedean right translation in upper-space coordinates. \code{Arch.\allowbreak{}radial} proves smoothness and identifies the complex Capelli operator with \((u^2-1/4)+\Delta^+/4\) on smooth real scalar fields. This is independent of the target eigenvalue.
\end{itemize}

\subsection{Absolutely convergent constant terms}\label{periods}

Let \(\mathbb A_K\) be the additive adeles of \(K\), viewed here as the upper unipotent radical by \(x\mapsto n(x)\). Let \(\widetilde F\) denote the adelic lift of a scalar field, and put \(F^R=F\circ R\).

\begin{lemma}[The two periods]\label{lem:period}
Let \(S\) be any measurable fundamental domain, up to null sets, for \(K\) acting by translation on \(\mathbb A_K\), and let \(\mu\) be an additive Haar measure. Fix an adelic matrix \(g\). For each of the two fields \(G=F,F^R\) in the construction,
\[
  \int_S |\widetilde G(n(x)g)|\,d\mu(x)<\infty,\qquad
  \int_S \widetilde G(n(x)g)\,d\mu(x)=0 .
\]
\end{lemma}

\begin{proof}
Finite additive approximation clears the denominators of the finite components. Subtracting a further Gaussian integer brings the complex coordinate into the closed unit disk. The resulting set \(T\), the product of that disk with the integral finite adeles, is compact. Since \(K+T\) covers \(\mathbb A_K\), countable subadditivity and the fundamental-domain identity give
\[
  \mu(S)\le\sum_{a\in K}\mu\bigl(S\cap(a+T)\bigr)
        =\sum_{a\in K}\mu\bigl((S-a)\cap T\bigr)=\mu(T)<\infty .
\]
This also treats unbounded choices of \(S\).

The chart sends \(n(x)g\) to a fixed height and a horizontal coordinate modulo the Gaussian lattice. At that height the sum of the absolute Fourier amplitudes is finite. It bounds both integrands uniformly in \(x\), since reflection just permutes the frequency labels. Finite volume now gives integrability and permits termwise integration. For each nonzero frequency one can translate the horizontal coordinate by half a period. This preserves integration on the additive quotient and negates the corresponding character. The constant coefficient is zero, so both integrals vanish.
\end{proof}

The Lean lemma \code{PeriodVolume.volume} gives the finite measure bound.
For each field, \code{Sections.actual\_period} gives both integrability and cancellation.
Applying the result to the field and its reflection gives \code{Sections.scalar\_periods}.
The proof of \code{Sections.lifts} uses its two zero means to establish cuspidality.

\subsection{Local parameters and twist separation}

For \(q=N\mathfrak p\), \(|p|=\sqrt q\). The middle \textbf{unnormalized} double-coset sum has eigenvalue \(\sqrt q\,a_{\mathfrak p}\). The two outer sums act as identity, by integral invariance and central invariance. Hence the Satake multiset at every finite place, including the place above 2, is the pair of roots of \[
 T^2-a_{\mathfrak p}T+1.
\] This is \code{Chart.\allowbreak{}satake}, with no separate temperedness premise. The infinite polynomial on both parents is \(u^2+(\lambda-1)/4\), with distinct roots \(\pm i\sqrt{\lambda-1}/2\). There is no real completion. Given the designated \code{Eigen.\allowbreak{}Forms} and central-character clauses, \code{attach} constructs the unitary cuspidal representation, verifies the vector relation, lifts central triviality from that nonzero vector, and identifies all the local multisets. The second representation has the conjugated Satake system. The split witness forces distinctness.

\paragraph{Twist exclusion.} A twist between two such representations has character \(\chi\) satisfying \(\chi^2=1\) by the common trivial central character. At a finite place, suppose both the representation and its twist have spherical vectors. With \(K_v=\mathrm{GL}_2(\mathcal O_v)\) choose a \(K_v\)-invariant functional \(L\) and a twist-fixed vector \(w\) with \(L(\pi(g)w)\ne0\) for some \(g\). Averaging and irreducibility give such a choice. If \(g_{ij}\) has maximal absolute value, for \(d\in\mathcal O_v^\times\) the two matrices \[
 I+(d-1)g e_j e_i^t/g_{ij},\qquad
 I+(d-1)e_j e_i^t g/g_{ij}
\] belong to \(K_v\), have determinant \(d\) and intertwine multiplication by \(g\). Applying \(L\) shows \(\chi_v(d)=1\). The infinite group \(\mathbb C^\times\) is connected. A quadratic character trivial on the finite units is therefore trivial here by the Gaussian class number one property. This proves the absence of any nontrivial self-twist, including the dihedral case of the upstream definition. A cross-twist would now imply equality, already excluded. The Lean steps are \code{BKLLink.\allowbreak{}rigid}, \code{twists} and \code{realize}.

This reasoning uses full finite level. At higher level a ramified quadratic pair twist could put the joint law on the two diagonals \(z=\pm x\). For a reflection-invariant parent the entire odd projection vanishes. The product clause also requires nonscalar infinite character. Separate marginal semicircle laws cannot dispose of these issues.

\section{From the arithmetic clauses to the joint law}\label{from-the-arithmetic-clauses-to-the-joint-law}

\subsection{Arithmetic inputs} The native build uses \code{[Fact AutomorphicRepresentationsGL.\allowbreak{}CharCusp]} and the following fields of \code{Upstream\ k}. In the combined proof these inputs come from the original GL$_n$ proof bodies.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \code{BKLLink.\allowbreak{}Components\ k}, consisting of finite local admissibility, the twist on the function model and local character evaluation.
\item
  \code{Eigen.\allowbreak{}Forms\ k\ 2\ (by\ decide)}, used through the comparison of adelic models, existence of a representation for a cuspidal eigenfunction, and agreement of its parameters with the function.
\item
  \code{AutomorphicRepresentationsGL.\allowbreak{}T.\allowbreak{}CentralCharacterExistsUnique}. Existence suffices in the proof.
\item
  \code{$\exists$\ D\ :\ Datum,\ Param.\allowbreak{}Bijection\ D\ k\ 2\ $\wedge$\ Joint.\allowbreak{}Sums\ D\ k\ $\wedge$\ Joint.\allowbreak{}Groups\ D\ k}. The same \(D\) must work in all three fields.
\end{enumerate}

Here \code{CharCusp} asserts that Hecke character lines are cuspidal in rank one. The prefix contains the theorem \code{AutomorphicRepresentationsGL.\allowbreak{}instFactCharCusp}. The upstream definition of untwistedness uses norm characters. \code{carrier/\allowbreak{}Direct.\allowbreak{}lean} constructs \code{FullPair} from the reciprocal Satake roots without a separate \code{Param.\allowbreak{}Characters} comparison. Central triviality is still used for normalization and twist rigidity.

In the original joint clauses~\cite[\texttt{Challenge.lean}, lines 25417--25464]{GLn}, the parameter bijection provides the two rank-two parameters. The joint sum clause supplies the simultaneous distribution and the normalized-family untwisted condition. The product clause uses nonscalarity, the absence of dihedral self-twists and pairwise twist separation to give containment of \(\mathrm{SU}(2)^2\). The local Frobenius match applies everywhere. For the reverse containment, each coordinate determinant equals one on the primes. Applying the class-mean identity to its squared distance from one and using full support of Haar measure gives determinant one on the compact group. The compact group is therefore exactly \(\mathrm{SU}(2)^2\), with its product Haar measure. Its two coordinate traces are independent.

For clarity, let \(\chi_0=1\), \(\chi_1=t\) and \(\chi_{j+2}=t\chi_{j+1}-\chi_j\). On the trace \(t=2\cos\theta\) the character is \(\sin((j+1)\theta)/\sin\theta\) away from the endpoints. The symmetric power construction works also at repeated roots. The product character has Haar mean \(\mathbf{1}_{(i,j)=(0,0)}\), since the two special unitary factors act independently and positive symmetric powers have no fixed vectors. The same character integrals follow by integrating the two sine factors against the semicircle measure. Character recursion and polynomial approximation identify the probability law on the compact square.

For fixed nonnegative integers \(i,j\), the quantitative prime statement~\cite[\texttt{Challenge.lean}, line 19933]{GLn} applied to those representations yields, for integer cutoffs, \[
 \sum_{N\mathfrak p\le X}\chi_i(x_{\mathfrak p})\chi_j(z_{\mathfrak p})\log N\mathfrak p
 = \mathbf{1}_{i=j=0}\,X + O_{i,j,F}(\sqrt X\log^2 X).
\] The bidegree \((0,0)\) controls the denominator. Partial summation for centered tests gives \(O(\sqrt X\log X)\) without logarithmic weights. Division by the count yields \(O(\log^2 X/\sqrt X)\). \code{polynomial\_\allowbreak{}rate} extends the bound by the character recursion. No uniformity in growing degrees, effective numerical error constant or rate for arbitrary continuous tests is claimed.

Writing \(M_{ij}\) for averages of \(x^iz^j\), conjugation gives \(M_{ij}=M_{ji}\) identically. The half-difference has \[
 E_X (b^-)^2=(M_{20}-M_{11})/2,\qquad
 E_X (b^-)^4=(M_{40}-4M_{31}+3M_{22})/8.
\] With the marginal second and fourth moments tending to 1 and 2, respectively, only \(M_{11}\to0\) and \(3M_{22}-4M_{31}\to3\) are necessary and sufficient. The theorem \code{BKL.\allowbreak{}Gaussian.\allowbreak{}criterion} states this weaker test. The full law gives \(M_{31}\to0\) and \(M_{22}\to1\) separately. Conjugation pairs all odd powers with their negatives. Since the variance limit is positive, the fourth-to-second-squared quotient has the same error order. Its limit is the ordinary kurtosis \(5/2\).

\subsection{Density of admissible reference primes} The product semicircle measure gives zero mass to every line \(t-w=2a\). Continuous tents shrinking to that line have integrals tending to zero by domination. For a fixed tent and sufficiently large \(X\), its plateau covers the interval \(|sB_{\mathfrak p}-a|\le\delta(X)\) whenever \(\delta(X)\to0\). Sending \(X\) to infinity first proves \[
 \frac{\#\{\mathfrak p:N\mathfrak p\le X,\ |sB_{\mathfrak p}-a|\le\delta(X)\}}{\pi_K(X)}
 \longrightarrow 0.
\] This is \code{OddLaw.\allowbreak{}shrink}. Taking \(a=\delta=0\) and using \(s\ne0\) proves \code{Conclusion.\allowbreak{}density\_\allowbreak{}zero}. Thus the prime used for the inverse calculation can be chosen from a density-one set. This proves the density assertion and completes the argument for Theorem~\ref{thm:law}, subject to the geometric verifications of Section~\ref{the-scalar-quotient-and-the-verified-adelic-construction}.

\paragraph{A corollary about tied norms.} The following change of ordering is a mathematical consequence outside the statement of \code{FiveLaws}. The local match in \code{Spherical.to\_pair} and \code{tempered\_of\_matches} in \code{Dependencies/BKL} puts both traces in \([-2,2]\) at every prime. A continuous test is therefore bounded by some \(C_f\) on the square. A given norm represents at most two prime ideals, since it is a power of a single rational prime and \(\mathbb Q(i)\) is quadratic. A partial last block omits at most one term of a completed sample of size \(M\). Replacing the full average by the partial average changes it by at most \(2C_f/M\). The degree-zero estimate gives \(M\gg X/\log X\) at final norm \(X\), preserving the fixed-polynomial rate. The density-one conclusion is also unchanged. This allows any ordering within ties, retaining every prime. Exact odd cancellation uses whole conjugate pairs.

\section{The scalar quotient and the verified adelic construction}\label{the-scalar-quotient-and-the-verified-adelic-construction}

This section relates the scalar convention to the Picard literature and describes the adelic and differential steps in the Lean proof.

\subsection{The scalar quotient}\label{scalar-resolution-and-the-quotient}

Write \(\Gamma\) for the projective Gaussian integral group above. An upper half-space fundamental region can be obtained by requiring \(|\mathrm{Re}\,z|,|\mathrm{Im}\,z|\le1/2\) and \(|z|^2+y^2\ge1\), then dividing by rotations. Indeed for primitive bottom rows \((c,d)\) a height maximizer exists by finiteness of rows with \(|cz+d|^2+|c|^2y^2\) bounded. Translate a maximizing point into the square. Conversely in the interior \(y^2>1/2\), so \(|c|^2\ge2\) gives a denominator greater than one. Unit \(c\) uses the nearest lattice point property and the sphere condition. The remaining identifications are unit rotations and translations. Up to null boundaries the resulting quotient consists of \(D\) and \(RD\). Restriction with the mass factor is an isometry onto the two supported \(L^2\) coordinates.

\paragraph{An alternative spectral argument.} The criterion \code{Resolution\ id} would obtain detection from a full scalar spectral resolution on the two sheets. Incomplete Eisenstein sums are even by conjugating the primitive rows. A cuspidal jump at \(\lambda\le1\) also vanishes by the form-domain argument and \code{lower\_mode}. This leaves the positive-frequency cuspidal part. For the Picard expansion see Then~\cite[pp.~10--11]{Then}, and for the projective and Hecke conventions take level \((1)\) in Liu and Qi~\cite[\S\S2.1--2.2]{LQ}. The proof of Theorem~\ref{thm:law} uses radial smoothing and simplicity in Section~\ref{from-the-scalar-quotient-to-the-weak-eigenline}. It needs no full scalar resolution.

\subsection{The common chart and the finite neighbours}\label{the-common-chart-and-the-finite-neighbours}

Write \(\mathcal O=\mathbb Z[i]\), \(K_f=\mathrm{GL}_2(\widehat{\mathcal O})\). For \(g=(g_\infty,g_f)\) choose \(b\in B(K)\) with \(g_f=b k_f\) and \(k_f\in K_f\). Lean chooses the inverse \(b^{-1}\). \code{Finite.\allowbreak{}primitive} first chooses a pivot of maximum valuation magnitude in the bottom row at each place. It forms a finite idele, since the entries are integral and the determinant is a unit almost everywhere. Principalize the pivot and determinant valuations and scale the rows accordingly. Now the lower row is primitive everywhere and the determinant has valuation magnitude one. Subtract a local multiple of the lower row from the upper to clear one entry. The other entry is integral by the determinant identity. The multiple can be zero outside finitely many places. \code{Approx.\allowbreak{}additive} matches the local multiples modulo local integers by one rational number. It builds each principal part using a power of the Gaussian prime label and Bézout, then sums the finitely many corrections. \code{Finite.\allowbreak{}triangular} follows.

Use the point \((b_\infty^{-1}g_\infty)\cdot(0,1)\). Two rational trivializations differ by an element of \(\mathrm{GL}_2(\mathcal O)\), generated projectively by translations, unit rotations and inversion by the Gaussian Euclidean algorithm. \code{Finite.\allowbreak{}compare} and \code{Frame.\allowbreak{}integral\_\allowbreak{}action} turn these changes into the required chamber equivalence. Central finite ideles are principalized in valuation, and complex scalars act trivially. The finite level is open by the integral-entry and determinant criterion. Choosing one reduction for each \(g_fK_f\) gives continuous matrix entries and exact equivariance under right translation at infinity. Surjectivity follows by that translation.

At \(v=(p)\), put \(K_v=\mathrm{GL}_2(\mathcal O_v)\) and choose a local uniformizer \(\pi\). The classes \(m_jK_v\) in \(K_v\operatorname{diag}(\pi,1)K_v/K_v\) correspond to index-\(q\) sublattices of the local standard lattice, or lines modulo \(p\). Equivalently take the columns of \[
 m_\infty=\begin{pmatrix}1&0\\0&p\end{pmatrix},
 \qquad m_d=\begin{pmatrix}p&-d\\0&1\end{pmatrix}\quad(d\bmod p).
\] The reduced columns span \(\langle(1,0)\rangle\) and \(\langle(-d,1)\rangle\), respectively. Right multiplication by \(K_v\) preserves the column lattice. The local stabilizer is the vanishing of a single upper-right residue entry. \code{LocalOrbit.\allowbreak{}bijection} proves the resulting orbit bijection after identifying the actual residue field with the Gaussian one. Left multiplication by \(k_v^{-1}\) compensates for the finite trivialization of \(g\). The new rational trivializations can be taken as \(b m_j\). At other finite places all \(m_j\) are units. At \(v\), after multiplication by \(m_j^{-1}\), the finite labels give \(\operatorname{diag}(\pi/p,1)\) and the extra label gives \(\left(\begin{smallmatrix}0&-1\\\pi/p&0\end{smallmatrix}\right)\). Both belong to \(K_v\) since \(\pi/p\) is a unit. At the complex place \(m_j^{-1}\) acts projectively by \(z\mapsto pz\) or \(z\mapsto(z+d)/p\), with the corresponding height factors. This is \code{Finite.\allowbreak{}adjust}. The proof includes the prime above two.

For \(b\) with diagonal \(a,d\) and unipotent \(n(x)\) one has \(b^{-1}n(x)b=n(dx/a)\). Put \(\xi=dx/a\). Additive approximation gives \(t\in K\) with \(\xi_f-t\in\widehat{\mathcal O}\), unique modulo \(\mathcal O\). A choice of \(t\) per finite coset is locally constant. The resulting point has unchanged height and horizontal coordinate shifted by \(\xi_\infty-t\). Principal translations change it by a Gaussian integer. Varying \(x_\infty\) supplies all complex translations. This proves \code{Finite.\allowbreak{}horizontal\_\allowbreak{}ok} and \code{Finite.\allowbreak{}cusp}.

\subsection{Checking the factor at the complex place}\label{checking-the-factor-at-the-complex-place}

This calculation uses the exact right-translation convention of \cite[\texttt{Challenge.lean}, lines 4000--4018]{GLn}. Let \(M=b_\infty^{-1}g_\infty\), \(H=MM^*\), \(z=H_{12}/H_{22}\) and \(y=|\det M|/H_{22}\). Write \(D_{ab}\) for the holomorphic half of the right Lie derivative, \(\tfrac12(L_{E_{ab}}-iL_{iE_{ab}})\). On center-invariant lifts \(D_{11}+D_{22}=0\). In one-based indices the challenge's column determinant becomes \[
 (D_{11}+u+\tfrac12)(D_{22}+u-\tfrac12)-D_{21}D_{12}
 =u^2-\tfrac14-D_{11}^2-D_{11}-D_{21}D_{12}.
\] The last three subtracted terms sum to \(\tfrac12\sum_{a,b}D_{ab}D_{ba}\) by the commutator identity. This quadratic expression is invariant under conjugation of the matrix basis by a unitary matrix, by invariance of the trace pairing. Right unitary invariance and the center therefore let us compute at \(M=\left(\begin{smallmatrix}y&z\\0&1\end{smallmatrix}\right)\).

In Wirtinger derivatives the conjugate matrix is held fixed. The path \(M\exp(tE_{11})\) scales the height by \(e^{t/2}\) in the holomorphic variables and leaves \(z,\bar z\) fixed. For the mixed derivative use \(M(I+s E_{21})(I+t E_{12})\). Its formal \(z,\bar z,y\) coordinates with fixed conjugate matrix are \[
 z+\frac{yt}{1+st},\quad \bar z+\frac{ys}{1+st},\quad \frac{y}{1+st}.
\] Only derivatives at zero are used, so no analytic continuation of a smooth field is needed. It follows that \[
 D_{11}F=\tfrac y2 F_y,\qquad
 D_{11}^2F=\tfrac{y^2}4F_{yy}+\tfrac y4F_y,\qquad
 D_{21}D_{12}F=y^2 F_{z\bar z}-y F_y.
\] Substitution gives \((u^2-\tfrac14)F+\tfrac14\Delta^+F\). The Lean derivation uses real derivatives of paths and their mixed accelerations in a moving matrix frame, so it does not require holomorphicity of \(F\). See \code{link/\allowbreak{}Capelli.\allowbreak{}lean}, \code{link/\allowbreak{}Acceleration.\allowbreak{}lean}, \code{link/\allowbreak{}Smooth.\allowbreak{}lean} and \code{link/\allowbreak{}Arch.\allowbreak{}lean}. The theorem \code{gaussian\_\allowbreak{}radial} discharges the operator hypothesis. \code{Radial.\allowbreak{}at\_\allowbreak{}eigen} and \code{infinity\_\allowbreak{}of\_\allowbreak{}radial} give the two infinite characters.

\section{Verification and scope}\label{verification}

\subsection{From the local construction to a closed theorem}

The spectral result is \code{GaussianChamber.Index.five\_modes}, applied to the weak reflection correspondence by \code{physical\_lines}. The source archive includes the required spectral certificates from revision \code{ad44f09e40cb}. Our separate Linux build from source used Lean 4.34.1. It reproduced 487 distinct module replays and 764 named axiom reports. The reports list only \code{propext}, \code{Classical.choice} and \code{Quot.sound}. At this stage \code{Smoothing.physical\_parents} constructs the parents. The arithmetic theorem \code{Smoothing.physical\_with\_arithmetic} still takes the rank-one instance and the clauses of Section~\ref{from-the-arithmetic-clauses-to-the-joint-law}.

The comparison build in \code{link/check.py} removes the local explicit rank-one \code{Fact} binder before elaboration against the original \code{Challenge.lean} signature \cite{GLn}. The solution prefix contains \code{AutomorphicRepresentationsGL.\allowbreak{}instFactCharCusp}. The linker \code{link/compose.py} checks that this declaration is present. Prefix definitions can already contain the instance, so the suffix need not refer to its name directly.

The linker preserves the solution export at revision \code{2e2c0bfdd88e} as a prefix \cite{MIT} and appends the declarations needed by the application. In \code{link/GaussianFinal.lean} the theorem \code{physical\_lines\_of\_gln} takes exactly four explicit arithmetic arguments. The last term applies it to the four \code{Results} proofs in the order listed after Theorem~\ref{thm:law}.

In the namespace \code{GaussianChamber.Carrier}, the resulting declaration has the following type, with no leading binders.
\begin{quote}\small\ttfamily
gaussian\_prime\_laws : FiveLaws gaussianChart id
\end{quote}
There are no remaining parameters or hypotheses. The definition of \code{FiveLaws} in \code{link/Certified.lean} contains the ordered simple list, the gap, the signed global lines and the identification of each line with its arithmetic pair. Inspection of the exported proof follows the references through \code{Sections.lifts} and both period lemmas to the volume theorem in Lemma~\ref{lem:period}.

\subsection{Comparing the environments}

The native check uses the statement file at \code{9924a353b78b} to recover the upstream types. The statement files at the two revisions agree byte for byte. The comparison matched the types of 5,942 shared declarations and all four theorem arguments. It also matched the bodies of 2,014 definitions by definitional equality. Nine statement-side proofs use placeholders, including the four applied theorems. Their solution-side counterparts supply actual proofs. The linked term uses these solution bodies. This distinction matters because a type comparison alone cannot establish any of the imported theorems.

In a separate clean Linux environment we rebuilt the application and checked the combined export with Lean 4.37.1's \code{con-leche} in verified mode. The prefix contained 2,314,919 declaration groups. The application added 23,617 groups and no axioms. The checker accepted all 2,338,536 groups and exited successfully.

The checker establishes validity in the exported environment. To associate its verdict with the stated theorem, \code{link/inspect\_term.py} reads the final name, type, proof head and arguments from the export. This relies on the verified-mode checker and the accuracy of the term inspection. Mathematical review must still assess the meaning of \code{FiveLaws}, \code{SimpleList} and the arithmetic interfaces, including the identification of the two prime coefficients. The replay is a project reproducibility check. The physical reduction to the billiard is a separate modeling assumption.

\subsection{Relation to other work}

The numerical spectrum and the parity pairing were studied by Then \cite{Then}. De Clerck, Hartnoll and Yang \cite{DHY} give the projection and its inversion and illustrate the odd coefficient distribution numerically. The modular example in \cite{HY} concerns a different billiard. Averages across automorphic forms, such as those in \cite{HYsigma}, also use a different sampling variable.

The algebraic Bianchi theorem of Boxer et al.~\cite{BCGNT} treats regular algebraic representations. The scalar principal series here has nonzero imaginary parameter. Rankin--Selberg estimates and functoriality can give information about low moments \cite{Walji,Ramakrishnan,GJ,BB}.

We mention Papers~VII and VIII for comparison. Neither is an additional premise of the linked proof. For unitary cuspidal representations of \(\mathrm{GL}_n\) over number fields, Paper~VII of OpenAI's arithmetic tensor curve series \cite[Theorems~1.1--1.2]{OAIseven} states that every local component is tempered and all zeros of the completed standard \(L\)-function lie on the critical line. Paper~VIII \cite[Theorems~1.1--1.3]{OAIeight} gives local and global reciprocity and functorial transfer. The algebraic representation \(\mathrm{Sym}^i\boxtimes\mathrm{Sym}^j\) of \(\mathrm{GL}_2\times\mathrm{GL}_2\) falls under its Theorem~1.3. Its trace on the two determinant-one Satake classes is the test \(\chi_i(x_{\mathfrak p})\chi_j(z_{\mathfrak p})\) of Section~\ref{from-the-arithmetic-clauses-to-the-joint-law}.

Our Lean proof uses the joint distribution and product group results in the \code{constantterm/gln} export \cite{GLn,MIT}. For the Gaussian chamber we certify the count, construct the pair from each weak eigenline and rule out nontrivial self-twists and twists between the two members. This yields the joint law for each mode, with error bounds for fixed polynomials. The density argument gives no finite cutoff for a reference prime.

\subsection{Data and code availability}

The \href{https://github.com/xangma/lean-preprints/tree/f0dbf1570a8d0745e18c38d83575412f6c1be5e1/gaussian-billiard}{Lean sources and replay guide} include the local application, the spectral certificates and the interface checks. Follow \code{link/README.md} with Lean 4.34.1 and the pinned Mathlib checkout. For the full replay, obtain the upstream proof \cite{MIT} and run \code{link/check.py} in complete mode. This builds and links the application and checks the combined proof. The application suffix requires the specified prefix.

The compressed upstream prefix is a separate download of about \(12.2\) GB. The full input to the checker was \(99{,}891{,}664{,}444\) bytes. Peak resident memory was \(145.06\) GiB in the recorded eight-thread run. These are measurements for that run.

\clearpage
\section*{Research methods and disclosures}
\noindent\textbf{Use of AI tools.} GPT-6.3 Astra helped prepare this edition. We used OpenAI Codex to develop the arguments for the spectral count and the passage from weak eigenlines to Hecke eigenfields, write and revise Lean proofs and verification scripts, search the literature, and draft and edit the text. Codex agents and Gemini reviewed earlier drafts. Later reviews used Claude Opus (final report by 5.6) and Gemini Neon via AgY, with selected sources and logs. We used Codex to check the suggestions and revise the work. Xan Morice-Atkinson prompted the models and coordinated the work. These reviews were automated. No part of the paper has been checked and understood by a human. The combined export check in Section~7.2 verifies the linked proof. Interpreting the physical model and relating the formal statements to the exposition require mathematical judgment.

\noindent\textbf{Proof record.} The formal sources correspond to revision \code{2efb16f32179}. The SHA-256 digest of the original \code{Gaussian.zip} begins with \code{e7bb9291ddd82953}. The external \(\mathrm{GL}_n\) solution is identified in \cite{MIT}.

\begingroup
\small\raggedright
\phantomsection
\pdfbookmark[1]{References}{references}
\bibliographystyle{unsrt}
\bibliography{ref}
\endgroup
\end{document}